\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={How many machines does Taillard's flow shop conjecture allow?}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}

\newcommand{\Prob}{\operatorname{Prob}}
\newcommand{\EE}{\operatorname{E}}
\newcommand{\LB}{\mathrm{LB}}
\newcommand{\Cst}{C^*}
\newcommand{\ist}{i^*}
\newcommand{\counts}{\mathcal N}
\newcommand{\file}[1]{\texttt{#1}}

\title[Taillard's flow shop conjecture]{How many machines does Taillard's flow shop conjecture allow?}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
In a permutation flow shop $n$ jobs pass $m$ machines, in the same order on every machine. In 1993 Taillard published test
instances that are still in use, with independent processing times, uniform on $\{1,\dots,99\}$, and conjectured that for a
fixed number $m$ of machines the smallest makespan equals a simple lower bound, given by the busiest machine, with a
probability that tends to $1$ as $n\to\infty$. Coutinho announced a proof in November 2026. A report version of the paper
asks only for $n/m\to\infty$. We determine how many machines are allowed. If $m\ln99/\ln n\to c$, and
$m\le n^a$ with a fixed $a<1/2$, then the probability tends to $1$ for $c\le1$, to $2/c-1$ for $1\le c\le2$ and to $0$ for
$c\ge2$. So the condition $n/m\to\infty$ is not enough. For $c<1$ the result follows already from an explicit bound
of Coutinho. The reason for the failure is that the busiest machine must never wait. So the second job must not be held up by
the first one on its way to this machine. This condition can be tested at once. It fails for $91$ of the $120$ test instances,
and for more than $80$ percent of the random instances with $20$ machines and up to $500$ jobs in our samples.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The permutation flow shop}

There are $n$ jobs and $m$ machines. Every job has to be processed on the machines $1,2,\dots,m$, in this order, and job $j$
needs the time $d_{ij}$ on machine $i$. A machine works on one job at a time, without interruption, and all machines process
the jobs in the same order. This is the \emph{permutation flow shop}. The problem is to find an order of the jobs for which the
\emph{makespan}, the time at which the last job leaves the last machine, is as small as possible. We write $\Cst$ for the
smallest makespan. Figure~\ref{fig:gantt} shows a schedule for three machines and the jobs $A,B,C,D$ with the times
\begin{equation}\label{eq:example}
\begin{array}{l|cccc}
 & A & B & C & D\\ \hline
\text{machine }1 & 1 & 2 & 4 & 3\\
\text{machine }2 & 5 & 6 & 4 & 5\\
\text{machine }3 & 3 & 4 & 2 & 1
\end{array}\;.
\end{equation}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.5cm,y=0.65cm]
\foreach \from/\till/\job in {0/1/A,1/3/B,3/7/C,7/10/D} {
  \draw (\from,3) rectangle (\till,3.7);
  \node at ({(\from+\till)/2},3.35) {$\job$};
}
\foreach \from/\till/\job in {1/6/A,6/12/B,12/16/C,16/21/D} {
  \draw[fill=black!15] (\from,2) rectangle (\till,2.7);
  \node at ({(\from+\till)/2},2.35) {$\job$};
}
\foreach \from/\till/\job in {6/9/A,12/16/B,16/18/C,21/22/D} {
  \draw (\from,1) rectangle (\till,1.7);
  \node at ({(\from+\till)/2},1.35) {$\job$};
}
\node[left] at (-0.3,3.35) {machine $1$};
\node[left] at (-0.3,2.35) {machine $2$};
\node[left] at (-0.3,1.35) {machine $3$};
\draw[->] (0,0.4) -- (23.5,0.4) node[right] {time};
\foreach \tick in {0,1,6,12,16,21,22} {
  \draw (\tick,0.3) -- (\tick,0.5);
}
\node[below] at (0,0.3) {$0$};
\node[below] at (1,0.3) {$1$};
\node[below] at (6,0.3) {$6$};
\node[below] at (12,0.3) {$12$};
\node[below] at (16,0.3) {$16$};
\node[below] at (20.9,0.3) {$21$};
\node[below] at (22.1,0.3) {$22$};
\draw[<->] (1,-0.7) -- (21,-0.7) node[midway,below] {$T_2=20$};
\draw (0,-0.8) -- (0,-0.6);
\draw (1,-0.8) -- (1,-0.6);
\draw (21,-0.8) -- (21,-0.6);
\draw (22,-0.8) -- (22,-0.6);
\node[below] at (0.3,-0.8) {$b_2=1$};
\node[below] at (21.7,-0.8) {$a_2=1$};
\end{tikzpicture}
\caption{The order $ABCD$ for the times in \eqref{eq:example}. Machine $2$ starts as early as possible, never waits,
and ends one unit of time before the end of the schedule. The makespan is $1+20+1=22$.}
\label{fig:gantt}
\end{figure}

\subsection{The lower bound and the conjecture}

For a machine $i$ let
\begin{equation}\label{eq:LB}
  T_i=\sum_{j=1}^nd_{ij},\quad b_i=\min_j\sum_{k<i}d_{kj},\quad a_i=\min_j\sum_{k>i}d_{kj},\quad
  \LB_i=b_i+T_i+a_i,\quad\LB=\max_i\LB_i .
\end{equation}
We call $T_i$ the \emph{load} of machine $i$, and the two sums the \emph{head} and the \emph{tail} of job $j$ at
machine $i$. Whatever the order is, machine $i$ cannot start before the time $b_i$. Then it has to work for the time
$T_i$, and after that its last job still needs at least the time $a_i$. So $\Cst\ge\LB$. In the example the loads are $10$,
$20$ and $10$, the bounds for the three machines are $16$, $22$ and $16$, and $\Cst=\LB=22$.

In 1993 Taillard \cite{Taillard} published $120$ test instances with $20$ to $500$ jobs and $5$, $10$ or $20$ machines, which
are widely used to this day \cite{ASS}. The times $d_{ij}$ are independent random numbers, uniformly distributed on
$\{1,\dots,99\}$. The number $\LB$ serves there to recognize easy instances: if a search finds an order with makespan $\LB$, then
the instance is solved. The test instances are random instances for which the best makespan that was found is far from $\LB$. We
quote the technical report \cite[p.~4]{Report}, the free version of \cite{Taillard}, in our notation:
\begin{quote}
This lower bound is easy to compute and we conjecture that:
\begin{equation}\label{eq:conj}
  \lim_{n/m\to\infty}\Prob(\Cst=\LB)=1 .
\end{equation}
\end{quote}
The report also gives the share of random instances for which a tabu search found an order with makespan $\LB$. With $5$
machines this happened in $35$, $41$ and $54$ percent of the instances with $20$, $50$ and $100$ jobs. So the share grows with
$n$ if $m$ is fixed. But for the fixed ratio $n/m=10$ it is $41$ percent for $50$ jobs and $5$ machines, $6$ percent for $100$
jobs and $10$ machines, and $0$ for $200$ jobs and $20$ machines.

The published article states the conjecture for a fixed number $m$ of machines and $n\to\infty$. (We could not open it and
rely on the quotation of \cite[p.~281]{Taillard} in \cite[p.~2]{CoutinhoT}.) Taillard's thesis \cite[p.~4]{Thesis}, also of
1993, fixes $m$ as well. The reason given there is that the share falls strongly when $m$ becomes large \cite[p.~5]{Thesis}. In
\cite[Conjecture 1]{ASS} the conjecture is quoted in this form too. So the conjecture is about fixed $m$, and
\eqref{eq:conj} is an earlier, stronger form that allows $m$ to grow. The question of this paper is how many machines are
allowed.

\subsection{What was known}

Let $m$ be fixed. The oldest probabilistic results for $m$ machines that we found compare the makespan with the largest load
$L=\max_iT_i$. Koryakin \cite{Koryakin} showed for a wide class of distributions that the quotient of the makespan of an arbitrary
order and $L$ tends to $1$ on average. Koryakin and Sevastyanov \cite{KS} gave a polynomial algorithm that finds, with high
probability, an order with a makespan of at most $L+\frac32(m-1)p+o(1)$, where $p$ is the largest processing time. (We know only
the abstracts of these two papers.) Alejandro-Soto, Segura and Trejo-S\'anchez \cite[Corollary 10]{ASS} prove that
$\Cst\le\frac{99}{50}\LB$ with
a probability that tends to $1$. Coutinho \cite{CoutinhoT} has a preprint with a proof of the conjecture for all bounded
distributions that are not constant, with rates. For our times and fixed $m$ the probability of $\Cst\ne\LB$ is of the order
$e^{-\Theta(n)}$ by Theorem 5 there. Proposition 1 there says that for fixed $n$ the probability of $\Cst=\LB$ tends to $0$ as
$m\to\infty$, so the convergence is not uniform in $m$. The table of the main results \cite[p.~4]{CoutinhoT} contains nothing
about numbers $m$ that grow with $n$. For two machines whose times have the same
distribution, a result of this kind is due to Ramudhin et al.\ \cite{RBCVW}, see \cite[Section 1.2]{Coutinho}.

A second preprint of Coutinho \cite{Coutinho} is about flow shops in several factories. For one factory and our times,
Theorem 16 and Remark 50 there say that for $m\ge2$
\begin{equation}\label{eq:coutinho}
  \Prob(\Cst\ne\LB)\le(4m-2)\exp\Bigl(-\frac n{8\cdot99^m}\Bigr)\qquad\text{if }n\ge4m(197m+99)\,99^m .
\end{equation}
Here $m$ may grow, and we see that $\Prob(\Cst=\LB)\to1$ if $m\le(1-\varepsilon)\ln n/\ln99$ with a fixed $\varepsilon>0$. We
did not find any result in the other direction, about larger $m$ with $n/m\to\infty$.

For the job shop the conjecture is made with $n/m\to\infty$ in \cite[p.~9]{Report} and also in \cite[pp.~9-10]{Thesis}, where it is
said explicitly that $m$ need not be fixed. The lower bound there is the maximum of the loads and of the lengths of the jobs.
For fixed $m$ Streeter and Smith \cite[Corollary 2]{SS} proved this conjecture.

\subsection{The result}

For $c>0$ let $\varphi(c)=\max(0,\min(1,2/c-1))$. So $\varphi(c)=1$ for $c\le1$, $\varphi(c)=2/c-1$ for $1\le c\le2$, and
$\varphi(c)=0$ for $c\ge2$.

\begin{theorem}\label{thm:main}
Let the times $d_{ij}$ be independent and uniformly distributed on $\{1,\dots,99\}$, and let $0<a<\frac12$ be fixed. Then
\[
  \Prob(\Cst=\LB)=\varphi\Bigl(\frac{m\ln99}{\ln n}\Bigr)+o(1)\qquad(n\to\infty),
\]
uniformly for all numbers $m$ of machines with $1\le m\le n^a$.
\end{theorem}

For $m=m(n)\le n^a$ this means the following.
\begin{enumerate}
\item[(i)] Few machines: if $\limsup m\ln99/\ln n\le1$, then $\Prob(\Cst=\LB)\to1$. This is the case if $m$ is
fixed, and also if $99^m\le n$ for all $n$.
\item[(ii)] Many machines: if $\liminf m\ln99/\ln n\ge2$, then $\Prob(\Cst=\LB)\to0$.
\item[(iii)] In between: if $m\ln99/\ln n\to c$ with $1<c<2$, then $\Prob(\Cst=\LB)\to2/c-1$, which is neither $0$
nor $1$.
\end{enumerate}
In (ii) we may take $m=\lfloor(\ln n)^2\rfloor$ or $m=\lfloor n^{1/3}\rfloor$. Then $n/m\to\infty$, but the probability tends to
$0$. So the condition $n/m\to\infty$ in \eqref{eq:conj} is not enough, and Taillard was right to fix $m$ later. For
fixed $m$, (i) contains a complete proof of the conjecture for the times in the test instances. It is not the first one, and
\eqref{eq:coutinho} gives (i) also for growing $m$ if $m$ is a little smaller than $\ln n/\ln99$. The rest of (i) and the parts
(ii) and (iii) are new, as far as we know.

The theorem is about the limit $n\to\infty$. For $1<c\le2$ the function $\varphi$ is not visible at any number of jobs that
occurs in practice, see Section~\ref{sec:numbers}. Some authors define $\LB$ as the maximum of the number in \eqref{eq:LB} and of
the lengths of all jobs \cite{ASS}. For large $n$ this changes nothing, because a job has at most the length $99m<n\le T_1$.

\subsection{The idea of the proof}\label{sec:idea}

The \emph{bottleneck} is the machine with the largest load. If $\LB$ is attained, then the bottleneck never waits between its
first and its last job. The first job needs at most $99$ units of time on it. So the second job has to arrive there at
most $99$ units of time after the first one. It cannot pass the first job on the way, and whenever it has caught up with the
first job, it is held up, like a car behind a truck.

If the number of machines before the bottleneck is smaller than $\ln n/\ln99$, by a small margin, then many jobs need only
one unit of time on each of these machines. They do not hold each other up, and they can start the schedule. If the number
is larger, then there is no such job. The first job, which must have the smallest head of all, spends more time on some of the
machines and less on others, in a random pattern. Only a bounded number of jobs have a head of nearly the same size, and their
patterns are different. The time by which the first job is slower than the second one, summed over the first $k$ machines,
behaves like a random walk that has to come back to nearly $0$ at the end. On the way it exceeds $99$, and then the second job
is held up. The same is true for the last two jobs and the machines behind the bottleneck.

Every machine is equally likely to be the bottleneck. If $m=c\ln n/\ln99$, then the share of the machines with at most
$\ln n/\ln99$ machines before them and at most $\ln n/\ln99$ behind them is $\varphi(c)$, up to a small error. This is the
formula in the theorem.

\section{Preliminaries}\label{sec:prelim}

From now on let $0<a<\frac12$ be fixed and $1\le m\le n^a$, and let $\lambda=\ln n/\ln99$, so that $99^\lambda=n$. We write $o(1)$ for
quantities that tend to $0$ as $n\to\infty$, uniformly in $m$ and in everything else that is not fixed. Something happens
\emph{with high probability} if its probability is $1-o(1)$.

\emph{Paths and mirror images.} We regard the times as a matrix with a row for every machine and a column for every job, in the
order in which the jobs are processed. A \emph{path} starts in the first cell of the first row, goes on in each step to the next
cell in the same row or column, and ends in the last cell of the last row. Its \emph{weight} is the sum of the times in its
cells. The makespan of the order is the largest weight of a path, see for example \cite[Section 2.1]{ASS}.

If we reverse the order of the rows and of the columns, then paths are read backwards, and their weights stay the same. So
$\Cst$ does not change if the machines are passed in the order $m,m-1,\dots,1$. Heads become tails, and $\LB$ stays the same
too. We call this the \emph{mirror image}. It transfers statements about the first jobs and the machines before the bottleneck
to the last jobs and the machines behind it.

\begin{lemma}\label{lem:sums}
Let $\zeta_1,\dots,\zeta_v$ be independent random variables, $v\ge1$, and let $\gamma>0$. Suppose that each $\zeta_k$ is
uniformly distributed on a finite arithmetic progression with difference $\gamma$ and at least two terms. Then
$\zeta_1+\dots+\zeta_v$ takes every value with probability at most $4/\sqrt v$.
\end{lemma}

\begin{proof}
We divide the terms of every progression into pairs of neighbors, with one term left over if their number is odd. Now
$\zeta_k$ can be chosen in two steps: first a pair or the term left over, a pair with twice the probability of a single term,
and then one of the two terms of the pair by tossing a fair coin. The first step gives a pair with probability at least $2/3$.
Let $M$ be the number of indices $k$ for which it gives a pair. If the results of all first steps are known and $M\ge1$, then
the sum is a constant plus $\gamma$ times a binomial random variable with parameters $M$ and $1/2$, which takes every
value with probability at most $M^{-1/2}$. The expectation of $M$ is at least $2v/3$, and its variance is at most $2v/9$. By
Chebyshev's inequality $M<v/3$ has probability at most $(2v/9)/(v/3)^2=2/v$. So the sum takes a given value with probability
at most $2/v+(3/v)^{1/2}\le4/\sqrt v$.
\end{proof}

\begin{lemma}\label{lem:loads}
Let $\ist$ be the machine with the largest load (the first one if there are several).
\begin{enumerate}
\item[(a)] With high probability $T_{\ist}-T_i>98n^a$ for all machines $i\ne\ist$.
\item[(b)] If this is the case, then $\LB=\LB_{\ist}$, and $\LB_i<\LB$ for all $i\ne\ist$.
\item[(c)] For every set $J$ of machines $\Prob(\ist\in J)=|J|/m+o(1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $f(x)=\Prob(T_1=x)$ and $s=\lfloor98n^a\rfloor$, and let $M$ be the number of machines $i$ with $T_i\ge T_{\ist}-s$. We
show that $\EE M\le1+o(1)$. Since always $M\ge1$, it follows that $M=1$ with high probability. The loads are independent and have
the same distribution, so
\[
  \EE M=m\sum_xf(x)\Prob(T_1\le x+s)^{m-1},\qquad m\sum_xf(x+s+1)\Prob(T_1\le x+s)^{m-1}\le1,
\]
because the second number is the probability that one machine has a larger load than all others. Let $y=50n+70\sqrt{n\ln n}$.
By Hoeffding's inequality \cite{Hoeffding} $\Prob(T_1>y)\le1/n$, so the terms with $x>y$ contribute at most $m/n=o(1)$ to $\EE M$. It
remains to show that $f(x)\le(1+o(1))f(x+s+1)$, uniformly for $n\le x\le y$.

The convolution of two log-concave sequences of nonnegative numbers without internal zeros is again log-concave
\cite[Proposition 2]{Stanley}. So $f$ is log-concave, and $f(x)/f(x+1)$ does not decrease for $n\le x<99n$. Let $\rho$ be the value
of this ratio at the integer part $y'$ of $50n+71\sqrt{n\ln n}$. We may assume $\rho>1$. If $n$ is large, then
$f(x)/f(x+s+1)\le\rho^{s+1}$ for $n\le x\le y$. Let $v=\lceil\sqrt{n\ln n}\,\rceil$. Then $f(z+v)\le\rho^{-v}f(z)$ for all
$z\ge y'$, and hence $\Prob(T_1\ge y'+v)\le\rho^{-v}$. On the other hand, divide the jobs into $r=\lceil5500\ln n\rceil$ groups of
$\lfloor n/r\rfloor$ or $\lceil n/r\rceil$ jobs. By the central limit theorem a group of $N$ jobs needs on machine $1$ at least the
time $50N+\sqrt N$ with probability at least $\frac13$, if $n$ is large. With probability at least $3^{-r}$ this is true for all
groups, and then $T_1\ge50n+r\sqrt{\lfloor n/r\rfloor}\ge50n+73\sqrt{n\ln n}\ge y'+v$. So $\rho^v\le3^r$, which means that
$\ln\rho=O(\sqrt{\ln n/n})$. Since $s+1=O(n^a)$ and $a<\frac12$, we get $\rho^{s+1}=1+o(1)$.

(b) For every machine $m-1\le b_i+a_i\le99(m-1)$. So $\LB_{\ist}-\LB_i\ge T_{\ist}-T_i-98(m-1)>0$ for $i\ne\ist$.

(c) By (a) the largest load occurs only once, with high probability. If this is the case, then by symmetry every machine is
equally likely to have it.
\end{proof}

\section{The first two jobs}\label{sec:first}

\begin{lemma}\label{lem:follow}
Let $n\ge2$, and let $i\ge2$ be a machine with $\Cst=\LB=\LB_i$. Let $p$ be the first and $q$ the second job in an order
with makespan $\Cst$. Then $p$ has the smallest head at machine $i$, that is $\sum_{r<i}d_{rp}=b_i$, and
\begin{equation}\label{eq:follow}
  \sum_{r=1}^kd_{rp}+\sum_{r=k}^{i-1}d_{rq}\le b_i+d_{ip}\qquad(1\le k\le i-1).
\end{equation}
In particular, the head of $q$ at machine $i$ is at most $b_i+98$, and
\begin{equation}\label{eq:walk}
  \sum_{r=1}^k(d_{rp}-d_{rq})\le98\qquad(1\le k\le i-1).
\end{equation}
\end{lemma}

\begin{proof}
Let every operation start as early as the order permits. The first job is never held up. So machine $i$ starts at the
time $\sum_{r<i}d_{rp}\ge b_i$. It has to work for the time $T_i$, and after that the last job still needs at least the
time $a_i$. Since the makespan is only $b_i+T_i+a_i$, machine $i$ starts exactly at the time $b_i$, and it never
waits between its first and its last operation. So $q$ starts on machine $i$ at the time $b_i+d_{ip}$. But $q$ can start
on machine $k$ only after $p$ has left it, which happens at the time $\sum_{r\le k}d_{rp}$, and from then on $q$ needs at
least the time $\sum_{r=k}^{i-1}d_{rq}$ to reach machine $i$. This is \eqref{eq:follow}. For $k=1$ we see that the head of
$q$ is at most $b_i+d_{ip}-d_{1p}\le b_i+99-1$. The head of $q$ is also at least $b_i$. We subtract it from
\eqref{eq:follow} and get $\sum_{r\le k}d_{rp}-\sum_{r<k}d_{rq}\le d_{ip}\le99$. Since $d_{kq}\ge1$, this implies
\eqref{eq:walk}.
\end{proof}

The mirror image of the lemma is about the last two jobs and the tails at a machine $i\le m-1$. Both conditions can be tested
quickly for a given instance. If at some machine $i$ with $\LB_i=\LB$ no two jobs $p$ and $q$ satisfy \eqref{eq:follow}, where
$p$ has the smallest head, or if no two jobs satisfy the mirror image, then $\Cst>\LB$. We use this in
Section~\ref{sec:numbers}.

\section{Few machines on both sides of the bottleneck}\label{sec:few}

The \emph{Steinitz lemma} says: if the vectors $x_1,\dots,x_N\in\mathbb R^m$ have the sum $0$ and norm at most $1$, for any
norm on $\mathbb R^m$, then they can be ordered in such a way that all partial sums have norm at most $m$. The constant $m$
is due to Grinberg and Sevast'yanov \cite{GS}, and \cite[Section 1.2]{EW} has a short proof. We use the largest absolute value
of a coordinate as the norm.

\begin{lemma}\label{lem:build}
Let $m\ge2$, let $i$ be a machine, and let $g\ge3m^2$ be an integer. Suppose that
\begin{enumerate}
\item[(a)] $T_i-T_k\ge300g$ for all machines $k\ne i$,
\item[(b)] there are at least $2g$ jobs $j$ with $d_{ij}=99$ and $d_{kj}=1$ for all $k<i$,
\item[(c)] there are at least $2g$ jobs $j$ with $d_{ij}=99$ and $d_{kj}=1$ for all $k>i$.
\end{enumerate}
Then $\Cst=\LB=\LB_i=T_i+m-1$.
\end{lemma}

\begin{proof}
By (b) and (c) we have $b_i=i-1$ and $a_i=m-i$, so $\LB_i=T_i+m-1$. Since $\LB_i\le\LB\le\Cst$, it is enough to find an order
with makespan at most $\LB_i$. Choose disjoint sets $A$ and $Z$ of $g$ jobs each, such that the jobs in $A$ are as in (b) and
the jobs in $Z$ as in (c). Let $W$ be the set of the other jobs, $n'$ their number, and $W_k$ their total time on
machine $k$. The jobs in $A$ and $Z$ contribute at most $2g\cdot98$ to $T_i-T_k$, so (a) gives
\begin{equation}\label{eq:gap}
  W_i-W_k\ge104g\qquad(k\ne i).
\end{equation}
In particular $W$ is not empty. The vectors $(d_{kj}-W_k/n')_{1\le k\le m}$ with $j\in W$ have the sum $0$, and their
coordinates have absolute value at most $98$. By the Steinitz lemma we can order $W$ in such a way that the total time
$S_k(w)$ of the first $w$ jobs on machine $k$ satisfies
\begin{equation}\label{eq:steinitz}
  \Bigl|S_k(w)-\frac w{n'}W_k\Bigr|\le98m\qquad(1\le k\le m,\ 0\le w\le n').
\end{equation}
So any $c$ consecutive jobs of $W$ together need at most the time $\frac c{n'}W_k+196m$ on machine $k$.

We process first the jobs of $A$, then the jobs of $W$ in this order, and then the jobs of $Z$. Let $d_i(u)$ be the
time of the job in column $u$ on machine $i$. Consider a path that enters row $i$ in column $u$ and leaves it in column $u'$. We
claim that its cells above row $i$ weigh at most
\begin{equation}\label{eq:above}
  (i-1)+\sum_{t<u}d_i(t),
\end{equation}
and its cells below row $i$ at most $(m-i)+\sum_{t>u'}d_i(t)$. Then the path weighs at most $(i-1)+T_i+(m-i)=\LB_i$, and the
lemma is proved. The second claim is the mirror image of the first one, with $A$ and $Z$ exchanged. Here \eqref{eq:steinitz} is
also true for the reversed order of $W$, because $S_k(n')=W_k$. So we only prove the first claim, and we may assume $i\ge2$. The
cells above row $i$ form a path from the first cell of the matrix to the cell in row $i-1$ and column $u$. In any $c$
consecutive columns it has at most $c+i-2$ cells.

\emph{Case 1: $u\le g$.} All these cells have weight $1$, and $u+i-2\le(i-1)+99(u-1)$.

\emph{Case 2: $u=g+w$ with $1\le w\le n'$.} The cells in the columns of $A$ weigh at most $g+i-2$. The other cells form at
most $i-1$ horizontal pieces, one in each row that is used, with at most $w+m-2$ cells together. By \eqref{eq:gap}
$W_k\le W_i$ for $k<i$. So the pieces weigh at most
\begin{align*}
  \frac{w+m-2}{n'}W_i+196m(m-1)&\le\frac w{n'}W_i+99(m-2)+196m(m-1)\\
  &\le S_i(w-1)+99+98m+99(m-2)+196m(m-1)\\
  &=S_i(w-1)+196m^2+m-99,
\end{align*}
where we used $W_i\le99n'$, \eqref{eq:steinitz}, and $S_i(w)\le S_i(w-1)+99$. Together the cells above row $i$ weigh at
most $(i-1)+S_i(w-1)+g+196m^2+m$, while \eqref{eq:above} is $(i-1)+S_i(w-1)+99g$. The claim follows from
$98g\ge294m^2\ge196m^2+m$.

\emph{Case 3: $u=g+n'+w$ with $1\le w\le g$.} The cells in the columns of $A$ again weigh at most $g+i-2$. In the columns of $W$
there are at most $i-1$ pieces with at most $n'+m-2$ cells together, and by \eqref{eq:gap} they weigh at most
\[
  \frac{n'+m-2}{n'}\max_{k<i}W_k+196m(m-1)\le W_i-104g+99m+196m(m-1)\le W_i-104g+196m^2 .
\]
In the columns of $Z$ there are at most $g+m-2$ cells, which weigh at most $99g+99m$. The sum is at most
$(i-1)+W_i-4g+196m^2+99m$, while \eqref{eq:above} is at least $(i-1)+W_i+99g$. The claim follows from
$103g\ge309m^2\ge196m^2+99m$.
\end{proof}

\begin{proposition}\label{prop:few}
Let $0<\varepsilon<1$. The probability that $\ist\le(1-\varepsilon)\lambda$ and $m+1-\ist\le(1-\varepsilon)\lambda$, but
$\Cst\ne\LB$, is $o(1)$.
\end{proposition}

\begin{proof}
If $m=1$, then always $\Cst=T_1=\LB$. The two conditions on $\ist$ imply $m+1\le2(1-\varepsilon)\lambda$. So we may assume that
$2\le m\le2\lambda$. We show that with high probability Lemma~\ref{lem:build} can be applied with $i=\ist$ and
$g=3m^2\le12\lambda^2$. If $n$ is large, then $300g\le98n^a$, and (a) holds with high probability by
Lemma~\ref{lem:loads}(a). Now let $i$ be any machine with $i\le(1-\varepsilon)\lambda$. The number of jobs as in (b) has
the binomial distribution with parameters $n$ and $99^{-i}$. Its expectation $\mu=n\,99^{-i}$ is at least
$n\,99^{-(1-\varepsilon)\lambda}=n^\varepsilon$. By Chebyshev's inequality the number is smaller than $\mu/2$ with
probability at most $4/\mu\le4n^{-\varepsilon}$. For large $n$ we have $n^\varepsilon/2\ge2g$. Since there are at most
$2\lambda$ machines, (b) holds with high probability for all $i\le(1-\varepsilon)\lambda$ at the same time. In the same way (c)
holds with high probability for all $i$ with $m+1-i\le(1-\varepsilon)\lambda$.
\end{proof}

\section{Many machines on one side of the bottleneck}\label{sec:many}

Now we show that $\LB$ is not attained, with high probability, if there are more than $(1+\delta)\lambda$ machines before the
bottleneck. We begin with the number of jobs that have a head close to the smallest one.

Let $h\ge1$, and let $F(x)$ be the probability that the sum of $h$ independent random variables, each of them uniformly
distributed on $\{1,\dots,99\}$, is at most $x$. This is the distribution function of the head of a job at machine $h+1$.

\begin{lemma}\label{lem:heads}
Let $\delta>0$ and $L\ge1$. There is a number $K$ that depends only on $\delta$ and $L$ with the following property. Let
$n\ge\max(2,L)$ and $h\ge(1+\delta)\lambda$, and let $x_1$ be the smallest integer with $nF(x_1)\ge L$. Then
$nF(x_1+98)\le K$.
\end{lemma}

\begin{proof}
Let $z=x_1-h\ge0$. The number of integer vectors $(u_1,\dots,u_h)$ with $u_k\ge0$ and $u_1+\dots+u_h\le z$ is
$\binom{h+z}z$. So $L/n\le F(x_1)\le99^{-h}\binom{h+z}z$. From $n=99^\lambda\le99^{h/(1+\delta)}$ we get
\begin{equation}\label{eq:binom}
  \binom{h+z}z\ge\frac{99^h}n\ge e^{\beta h}\qquad\text{with }\beta=\frac{\delta\ln99}{1+\delta}.
\end{equation}
As $\gamma\ln(e(1+1/\gamma))$ tends to $0$ for $\gamma\to0$, we can choose $\gamma\in(0,1)$, depending only on $\delta$,
such that this number is smaller than $\beta$. If $1\le z\le\gamma h$, then
$\binom{h+z}z\le(e(h+z)/z)^z\le(e(1+1/\gamma))^{\gamma h}<e^{\beta h}$, because $z\ln(e(1+h/z))$ increases with $z$. This
contradicts \eqref{eq:binom}, and so does $z=0$. Hence $z>\gamma h$.

The sequence $F(h),F(h+1),\dots$ is log-concave, by \cite[Proposition 2]{Stanley} as in the proof of Lemma~\ref{lem:loads}: up
to any given term it is the beginning of the convolution of the uniform distribution on $\{1,\dots,99\}$, taken $h$ times, and
a long enough sequence $1,1,\dots,1$. So the ratio $R(x)=F(x-1)/F(x)$ does not decrease for $x>h$. This gives
\[
  99^{-h}=F(h)=F(x_1)\prod_{x=h+1}^{x_1}R(x)\le R(x_1)^z .
\]
Therefore $R(x)\ge R(x_1)\ge99^{-h/z}\ge99^{-1/\gamma}$ for all $x\ge x_1$. Since $nF(x_1-1)<L$, we get
$nF(x_1+98)\le99^{99/\gamma}\,nF(x_1-1)<99^{99/\gamma}L$. This number is $K$.
\end{proof}

\begin{lemma}\label{lem:walk}
There is a constant $C$ with the following property. Let $\xi_1,\dots,\xi_h$ be independent, where $\xi_k$ is uniformly
distributed on $\{-w_k,-w_k+2,\dots,w_k-2,w_k\}$ with an integer $0\le w_k\le98$. Suppose that $v\ge1$ of the numbers $w_k$ are not
$0$. Then the sums $D(k)=\xi_1+\dots+\xi_k$ satisfy
\[
  \Prob\bigl(D(k)\le98\text{ for }1\le k\le h,\text{ and }-98\le D(h)\le0\bigr)
  \le\frac C{\sqrt v}\,\Prob\bigl(|D(h)|\le98\bigr).
\]
\end{lemma}

\begin{proof}
For $v=1$ this is true with $C=1$. Let $v\ge2$.

\emph{The right side.} All values of $D(h)$ have the same parity. On the integers with this parity the distribution of
$D(h)$ is symmetric and unimodal, because it is a convolution of symmetric and unimodal distributions
\cite[Proposition 1]{Stanley}. So $\Prob(D(h)=x)$ does not increase when $|x|$ grows. The variance of $\xi_k$ is
$w_k(w_k+2)/3<58^2$. By Chebyshev's inequality $|D(h)|<116\sqrt v$ has probability at least $3/4$. At most
$116\sqrt v+1\le117\sqrt v$ integers $x$ of the given parity satisfy $|x|<116\sqrt v$. At least $98$ of them satisfy
$|x|\le98$, and these are the most likely ones. So
$\Prob(|D(h)|\le98)\ge\frac34\cdot\frac{98}{117\sqrt v}\ge\frac1{2\sqrt v}$.

\emph{The left side.} Choose $s$ such that exactly $\lfloor v/2\rfloor$ of the numbers $w_1,\dots,w_s$ are not $0$. Let
$\tau$ be the first index $k\le s$ with $D(k)>98$, if there is one. Then $D(\tau)\le98+98$. If $D(s)>196$, then $\tau$ exists
and $D(s)-D(\tau)>0$. When $\tau$ and $\xi_1,\dots,\xi_\tau$ are given, the distribution of $D(s)-D(\tau)$ is symmetric, so this
difference is positive with probability at most $\frac12$. Hence $\Prob(D(s)>196)\le\frac12\Prob(\tau\text{ exists})$, and
\[
  \Prob(D(k)\le98\text{ for }1\le k\le s)\le1-2\Prob(D(s)>196)=\Prob(|D(s)|\le196).
\]
At most $197$ integers of one parity satisfy $|x|\le196$. So by Lemma~\ref{lem:sums} the right side is at most
$197\cdot4/\sqrt{\lfloor v/2\rfloor}$. When $\xi_1,\dots,\xi_s$ are given, $-98\le D(h)\le0$ requires that the sum of the other
$\xi_k$ is one of at most $50$ integers. By Lemma~\ref{lem:sums} this has probability at most $50\cdot4/\sqrt{\lceil v/2\rceil}$.
So the left side of the claim is at most $C'/v$ with an absolute constant $C'$, and the lemma holds with $C=\max(1,2C')$.
\end{proof}

Now let $h\ge(1+\delta)\lambda$, and let $x_1$ be as in Lemma~\ref{lem:heads}. For two different jobs $p$ and $q$ let $X_p$ and
$X_q$ be their heads at machine $h+1$, and let $E_{pq}$ be the event that
\begin{equation}\label{eq:E}
  X_p\le x_1,\qquad X_p\le X_q\le X_p+98,\qquad\sum_{r=1}^k(d_{rp}-d_{rq})\le98\quad(1\le k\le h).
\end{equation}

\begin{lemma}\label{lem:pairs}
Let $\delta>0$ and $L\ge1$ be fixed. Then $n^2\Prob(E_{pq})\to0$ for $n\to\infty$, uniformly for all $h\ge(1+\delta)\lambda$.
\end{lemma}

\begin{proof}
Let $\sigma_k=d_{kp}+d_{kq}$ and $\xi_k=d_{kp}-d_{kq}$ for $1\le k\le h$, and $D(k)=\xi_1+\dots+\xi_k$. If $\sigma_k$ is given, then
$\xi_k$ is uniformly distributed on $\{-w_k,-w_k+2,\dots,w_k\}$ with $w_k=\min(\sigma_k-2,198-\sigma_k)\le98$. In particular
$w_k=0$ if and only if $d_{kp}=d_{kq}\in\{1,99\}$. Let $v$ be the number of indices $k$ with $w_k\ne0$, and fix an integer
$v_0\ge1$.

\emph{The case $v\ge v_0$.} If $E_{pq}$ occurs, then $X_p+X_q=\sum_k\sigma_k\le2x_1+98$, $D(k)\le98$ for all $k$, and
$-98\le D(h)\le0$. We apply Lemma~\ref{lem:walk} for given $\sigma_1,\dots,\sigma_h$ and obtain
\[
  \Prob(E_{pq},\,v\ge v_0)\le\frac C{\sqrt{v_0}}\,\Prob\bigl(X_p+X_q\le2x_1+98\text{ and }|X_p-X_q|\le98\bigr).
\]
The event on the right implies that $X_p$ and $X_q$ are at most $x_1+98$. So its probability is at most
$F(x_1+98)^2\le K^2/n^2$.

\emph{The case $v<v_0$.} Since $h\to\infty$ we may assume $h\ge v_0$. Now $d_{kp}=d_{kq}$ for all $k$ in some set of $h-v_0$ indices.
When the times of $p$ are given, this has probability at most $\binom h{v_0}99^{v_0-h}\le h^{v_0}99^{v_0-h}$. Moreover $E_{pq}$
requires $X_p\le x_1$. So
\[
  \Prob(E_{pq},\,v<v_0)\le F(x_1)\,h^{v_0}99^{v_0-h}\le\frac Kn\,h^{v_0}99^{v_0-h}.
\]

Since $n\le99^{h/(1+\delta)}$, we have $n\,99^{-h}\le99^{-\delta h/(1+\delta)}$. Together we get
\[
  n^2\Prob(E_{pq})\le\frac{CK^2}{\sqrt{v_0}}+K\,h^{v_0}99^{v_0}\,99^{-\delta h/(1+\delta)}.
\]
For $n\to\infty$ also $h\to\infty$, and the second term tends to $0$ for every fixed $v_0$. Since $v_0$ was arbitrary, this
proves the lemma.
\end{proof}

\begin{proposition}\label{prop:many}
Let $\delta>0$. The probability that $\ist-1\ge(1+\delta)\lambda$ and $\Cst=\LB$ is $o(1)$, and so is the probability that
$m-\ist\ge(1+\delta)\lambda$ and $\Cst=\LB$.
\end{proposition}

\begin{proof}
The second statement is the mirror image of the first one. The position of the bottleneck and the heads at the bottleneck
are not independent. To deal with this, let $N_{kb}$ be the number of jobs $j$ with $d_{kj}=b$, for $1\le k\le m$ and
$1\le b\le99$, and let $\counts$ be the collection of all these numbers. If $\counts$ is given, then the rows of the matrix are
independent, and each row is a random arrangement of its entries, where all arrangements are equally likely. The loads, and
with them $\ist$, are functions of $\counts$.

Let $G$ be the event that $|N_{kb}-n/99|\le\sqrt{n\ln n}$ for all $k$ and $b$, and $T_{\ist}-T_i>98n^a$ for all $i\ne\ist$. By
Hoeffding's inequality \cite{Hoeffding} the first condition fails with probability at most $99m\cdot2n^{-2}=o(1)$. With
Lemma~\ref{lem:loads}(a) we see that $G$ has probability $1-o(1)$.

From now on let $\counts$ be given, such that $G$ occurs and $h=\ist-1\ge(1+\delta)\lambda$. We write $\Prob_{\counts}$ and
$\EE_{\counts}$ for the conditional probability and expectation, and $\eta=\sqrt{\ln n/n}$. Let $p\ne q$ be jobs and
$b,b'\in\{1,\dots,99\}$. Then $\Prob_{\counts}(d_{kp}=b)=N_{kb}/n=(1+O(\eta))/99$, and
\[
  \Prob_{\counts}(d_{kp}=b,\ d_{kq}=b')\le\frac{N_{kb}N_{kb'}}{n(n-1)}\le\frac{1+O(\eta)}{99^2}.
\]
The rows are independent, and $h\eta<n^a\eta=o(1)$. So a product of $h$ such error factors is $1+o(1)$. Therefore an event that
depends only on the times of $p$ on the first $h$ machines has the conditional probability $1+o(1)$ times its probability
without the condition. For an event that depends only on the times of $p$ and $q$ on these machines, the conditional
probability is at most $1+o(1)$ times the probability without the condition.

Let $L\ge1$ be fixed, and let $x_1$ and $K$ be as in Lemma~\ref{lem:heads}. Let $N$ be the number of jobs that have a
head of at most $x_1$ at machine $\ist$. Then $\EE_{\counts}N=(1+o(1))\,nF(x_1)$ and
$\EE_{\counts}N(N-1)\le(1+o(1))\,n^2F(x_1)^2$, where $L\le nF(x_1)\le K$. So the conditional variance of $N$ is at most
$\EE_{\counts}N+o(1)$, and Chebyshev's inequality gives
\[
  \Prob_{\counts}(N=0)\le\frac{\EE_{\counts}N+o(1)}{(\EE_{\counts}N)^2}\le\frac1L+o(1).
\]

Suppose that $\Cst=\LB$ and $N\ge1$, and let $p$ and $q$ be the first two jobs in an order with makespan $\Cst$. By
Lemma~\ref{lem:loads}(b) we have $\LB=\LB_{\ist}$ if $n$ is large. So Lemma~\ref{lem:follow} says that $p$ has the smallest head
at machine $\ist$, which is at most $x_1$ because of $N\ge1$, that the head of $q$ is larger by at most $98$, and that
\eqref{eq:walk} holds. In other words, $E_{pq}$ occurs. By Lemma~\ref{lem:pairs} the conditional expectation of the
number of pairs $p\ne q$ for which $E_{pq}$ occurs is at most $(1+o(1))\,n^2\Prob(E_{pq})=o(1)$. Hence
$\Prob_{\counts}(\Cst=\LB)\le1/L+o(1)$. This is true for every fixed $L$, so $\Prob_{\counts}(\Cst=\LB)=o(1)$, uniformly for
all $\counts$ that we have to consider.
\end{proof}

\section{Proof of the theorem}\label{sec:proof}

For a real number $t\ge1$ let $J(t)$ be the set of all machines $i$ with $i\le t$ and $m+1-i\le t$. If $t\ge m$, then all $m$
machines belong to $J(t)$. If $t<m$, then $J(t)$ consists of the integers from $m+1-\lfloor t\rfloor$ to $\lfloor t\rfloor$, and
their number is $\max(0,2\lfloor t\rfloor-m)$. Since $\varphi(c)=\max(0,\min(1,2/c-1))$, we get
\begin{equation}\label{eq:J}
  \frac{|J(t)|}m=\varphi\Bigl(\frac mt\Bigr)\ \text{ if }t\ge m,\qquad
  \Bigl|\frac{|J(t)|}m-\varphi\Bigl(\frac mt\Bigr)\Bigr|\le\frac2m\ \text{ if }t<m.
\end{equation}

Let $0<\varepsilon<\frac12$. By Proposition~\ref{prop:few}, Lemma~\ref{lem:loads}(c) and \eqref{eq:J} with
$t=(1-\varepsilon)\lambda$,
\[
  \Prob(\Cst=\LB)\ge\Prob\bigl(\ist\in J((1-\varepsilon)\lambda)\bigr)-o(1)
  =\varphi\Bigl(\frac m{(1-\varepsilon)\lambda}\Bigr)-o(1).
\]
The error $2/m$ in \eqref{eq:J} is $o(1)$ here, because it is needed only if $m>(1-\varepsilon)\lambda$. In the same way
Proposition~\ref{prop:many} with $\delta=\varepsilon$ gives
\[
  \Prob(\Cst=\LB)\le\Prob\bigl(\ist-1<(1+\varepsilon)\lambda,\ m-\ist<(1+\varepsilon)\lambda\bigr)+o(1)
  \le\varphi\Bigl(\frac m{(1+\varepsilon)\lambda+1}\Bigr)+o(1).
\]
It remains to compare both bounds with $\varphi(m/\lambda)$. If $m\le\lambda/2$, all three values of $\varphi$ are $1$. Let
$m>\lambda/2$. By definition $|\varphi(c)-\varphi(c')|\le2\,|1/c-1/c'|$ for all $c,c'>0$. So both bounds differ from
$\varphi(m/\lambda)$ by at most $2(\varepsilon\lambda+1)/m+o(1)\le4\varepsilon+o(1)$. Hence
$|\Prob(\Cst=\LB)-\varphi(m/\lambda)|\le4\varepsilon+o(1)$, uniformly in $m$. Since $\varepsilon$ was arbitrary, this proves
Theorem~\ref{thm:main}.\qed

\section{Instances of practical size}\label{sec:numbers}

The limit in Theorem~\ref{thm:main} is far away from the sizes that occur in practice. For $200$ jobs and $5$ machines
$c=m\ln99/\ln n$ is about $4.3$ and $\varphi(c)=0$, but the tabu search reached $\LB$ in $65$ percent of the random instances
\cite[p.~5]{Thesis}. For $1<c\le2$ the function $\varphi$ is not visible at all: the number of jobs that compete for the second
place is bounded as $n\to\infty$, but the bound $K$ in Lemma~\ref{lem:heads} is enormous, and the chance of each of them falls
only slowly with the number of machines. But Lemma~\ref{lem:follow} holds for every single instance, and it is useful for the
usual sizes.

\emph{How often can the bound be attained?} We tested random instances for the condition of Lemma~\ref{lem:follow} and its mirror
image, at the machines with $\LB_i=\LB$. If one of them is not satisfied by any two jobs, then $\Cst>\LB$. This is a fast and
weaker form of a known test: if it excludes $\Cst=\LB$, then the prefix-suffix bound $\LB_{2,2}$ of \cite[Definition 6]{ASS} is at
least $\LB+1$. Table~\ref{tab:sizes} has the results next to the shares in \cite[Table 1]{Report}. Up to the errors of the
samples, $\Prob(\Cst=\LB)$ lies between the two columns, because the tabu search may miss an order with makespan $\LB$, and our
condition is only necessary. Table~\ref{tab:ratio} is about fixed ratios $n/m$. There the share falls quickly when $m$ grows. The
reason is that the difference of two random times has the variance $(99^2-1)/6\approx1633$. So the sum in \eqref{eq:walk} has a
standard deviation of about $40\sqrt k$, and for $k\ge6$ this is about $98$ or more.

\begin{table}[ht]
\centering
\begin{tabular}{rrrrrr}
\toprule
jobs & machines & $n/m$ & reached in \cite{Report} & satisfied & excluded\\
\midrule
$20$ & $5$ & $4$ & $35$ & $60$ & $5$\\
$50$ & $5$ & $10$ & $41$ & $68$ & $4$\\
$100$ & $5$ & $20$ & $54$ & $75$ & $8$\\
\midrule
$20$ & $10$ & $2$ & $1$ & $27$ & $6$\\
$50$ & $10$ & $5$ & $3$ & $34$ & $7$\\
$100$ & $10$ & $10$ & $6$ & $39$ & $4$\\
$200$ & $10$ & $20$ & $28$ & $44$ & $9$\\
\midrule
$20$ & $20$ & $1$ & $0$ & $9$ & $10$\\
$50$ & $20$ & $2.5$ & $0$ & $11$ & $8$\\
$100$ & $20$ & $5$ & $0$ & $12$ & $10$\\
$200$ & $20$ & $10$ & $0$ & $16$ & $10$\\
$500$ & $20$ & $25$ & & $17$ & $10$\\
\bottomrule
\end{tabular}
\caption{Random instances of the sizes of the test instances. Reached: share of the instances for which the tabu search in
\cite{Report} found an order with makespan $\LB$. (For $500$ jobs the report counts makespans up to $1.02\,\LB$.) Satisfied: share
of the instances in our samples that Lemma~\ref{lem:follow} and its mirror image do not exclude. Both are in percent, and the
standard error of our samples is less than $1$. Excluded: number of the ten test instances of this size for which $\Cst>\LB$
follows from the lemma.}
\label{tab:sizes}
\end{table}

\begin{table}[ht]
\centering
\begin{tabular}{lrrrr}
\toprule
 & $m=5$ & $m=10$ & $m=20$ & $m=50$\\
\midrule
$n/m=10$ & $68$ & $39$ & $16$ & $3$\\
$n/m=100$ & $84$ & $54$ & $22$ & $3$\\
\bottomrule
\end{tabular}
\caption{The share in the fifth column of Table~\ref{tab:sizes} for two fixed values of $n/m$, in percent (standard error less
than $1.5$).}
\label{tab:ratio}
\end{table}

\emph{The test instances.} We generated them again from the initial values of the random number generator, and found the $120$
values of $\LB$ that are printed in \cite[Table 2]{Report}. For $91$ of them Lemma~\ref{lem:follow} or its mirror image
shows that $\Cst>\LB$, among them $48$ of the $50$ instances with $20$ machines. This takes about a second for all instances
together. For the other $29$ instances $\Cst>\LB$ is known too, by harder work: Taillard's list of the best known bounds
\cite{Page} has a lower bound larger than $\LB$ for each of the $120$ instances. (Instances with a large gap were selected.)

\emph{The smallest heads.} A weaker necessary condition is that at least two jobs have a head of at most $b_i+98$.
Table~\ref{tab:heads} has the exact probability of this for a given machine with $h$ machines before it. It is
$1-\sum_xn(F(x)-F(x-1))(1-F(x+98))^{n-1}$ with $F$ as in Section~\ref{sec:many}. It falls when $h$ grows, but slowly. So for
these sizes the main obstacle is not the size of the second head. The second job is held up on its way.

\begin{table}[ht]
\centering
\begin{tabular}{rccccc}
\toprule
$h$ & $n=20$ & $n=100$ & $n=500$ & $n=10^4$ & $n=10^6$\\
\midrule
$9$ & $0.940$ & $0.981$ & $0.995$ & $1.000$ & $1.000$\\
$19$ & $0.825$ & $0.906$ & $0.945$ & $0.979$ & $0.996$\\
$99$ & $0.500$ & $0.603$ & $0.673$ & $0.758$ & $0.836$\\
$199$ & $0.380$ & $0.472$ & $0.538$ & $0.624$ & $0.710$\\
\bottomrule
\end{tabular}
\caption{The probability that at least two of $n$ jobs have a head of at most $b_i+98$ at machine $i=h+1$.}
\label{tab:heads}
\end{table}

\section{Remarks and open questions}\label{sec:open}

\emph{Other ranges of times.} Let the times be uniformly distributed on $\{1,\dots,\ell\}$ with a fixed $\ell\ge2$. Then
Theorem~\ref{thm:main} holds with $\ln\ell$ in place of $\ln99$. The proof is the same, with $\ell$ in place of $99$, $\ell-1$ in
place of $98$, and constants that depend on $\ell$. In the proof of Lemma~\ref{lem:walk} it is enough that some integer of each
parity satisfies $|x|\le\ell-1$. We have not worked out other distributions.

\emph{The size of the gap.} If all $n$ jobs are ordered as in \eqref{eq:steinitz}, then a path consists of at most $m$ horizontal
pieces with $n+m-1$ cells together, and its weight is at most $\frac{n+m-1}n\max_kT_k+196m^2$. So $\Cst-\LB\le99m+196m^2$ for every
instance with times in $\{1,\dots,99\}$. This is a known application of the Steinitz lemma \cite{Barany,Sevastyanov}. For
$m\le n^a$ and large $n$ the ratio $\Cst/\LB$ is always close to $1$. What fails for many machines is the equality.

\emph{Schedules in which jobs may pass each other.} Theorem~\ref{thm:main} remains true if the order of the jobs may differ from
machine to machine and $\Cst$ is the smallest makespan of all these schedules. $\LB$ is a lower bound for them too, and
Section~\ref{sec:few} needs no change. Lemma~\ref{lem:follow} holds if $p$ and $q$ are the first two jobs on machine $i$: as before,
machine $i$ starts at the time $b_i$ and never waits. So $p$ starts at the time $0$ and is never held up, and no other job can start
on a machine $k<i$ before $p$ has left it. This is clear for $k=1$, and if it is true for $k$, then every other job arrives at
machine $k+1$ when $p$ has already started there. The rest of the proof is the same.

\emph{Open questions.}

\begin{enumerate}
\item[(1)] The conjecture for the job shop is proved for a fixed number of machines \cite{SS}. Is it true for $n/m\to\infty$ when
$m$ grows? The lower bound for the job shop has no heads and tails, and the argument of Section~\ref{sec:first} does not apply.
\item[(2)] Does $\Prob(\Cst=\LB)$ tend to $0$ also for $m\ge\sqrt n$, as long as $n/m\to\infty$?
\item[(3)] For $10$ or $20$ machines and a few hundred jobs Table~\ref{tab:sizes} leaves a wide gap. What is the probability that
$\LB$ is attained there, and how large is $\Cst-\LB$ for a typical instance?
\end{enumerate}

\section{Programs}\label{sec:programs}

Two programs in Python accompany this paper as ancillary files, with the data of the test instances and of the tables in
\file{data.json}. They need no other packages, share no code, and run for a few minutes. The program \file{verify.py} produces
Tables~\ref{tab:sizes} to~\ref{tab:heads}, with bounds for the rounding errors in Table~\ref{tab:heads}. It also tests
Lemma~\ref{lem:follow} on $3000$ small random instances with all orders of the jobs, and Lemma~\ref{lem:build} on instances with
$2$ to $4$ machines in which the partial sums come close to the limit in \eqref{eq:steinitz}. The program
\file{second\_check.py} finds the same numbers in other ways. It tests Lemma~\ref{lem:follow} in all instances of $11$ small
sizes, compares the inequalities in the proofs of Lemmas~\ref{lem:sums} and~\ref{lem:walk} with exact distributions, counts the
pairs in Lemma~\ref{lem:pairs} for times $1$ and $2$, and builds orders with makespan $\LB$ as in Lemma~\ref{lem:build} for
random instances with $2$ machines and $400{,}000$ jobs. No computation is used in the proofs.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}